\documentclass[11pt]{article}

\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{tikz}
\usepackage{tikzpagenodes}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Euclidean Transport Update for the Multiplication Table},pdfauthor={Fr\'ed\'eric D. W. Heidenthal-K\"onig},pdflang={en}}

\newcounter{changemark}
\newcommand{\MarginInsertionGlyph}{%
  \begin{tikzpicture}[x=.78ex,y=.78ex,baseline=-.45ex]
    \node[font=\scriptsize\sffamily,inner sep=0pt,outer sep=0pt,text=black!35]
      at (0,1.08) {a};
    \draw[draw=black!35,line width=.52pt,line cap=round,line join=round]
      (-.72,.28)--(0,-.50)--(.72,.28);
  \end{tikzpicture}%
}
\newcommand{\ChangeStart}{%
  \stepcounter{changemark}%
  \tikz[remember picture,overlay]\coordinate (changestart-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=12mm]current page.west |- changestart-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}
\newcommand{\ChangeEnd}{%
  \tikz[remember picture,overlay]\coordinate (changeend-\arabic{changemark});%
  \begin{tikzpicture}[remember picture,overlay]
    \node[anchor=center,inner sep=0pt,font=\normalsize\ttfamily,text=black!35] at
      ([xshift=-12mm]current page.east |- changeend-\arabic{changemark}) {\_};
  \end{tikzpicture}%
}

\title{Euclidean Transport Update for the Multiplication Table}
\author{Fr\'ed\'eric D. W. Heidenthal-K\"onig\enspace\enspace\textit{in}\enspace\enspace D\kern0.141em I\kern0.141em A\kern0.141em L\kern0.141em O\kern0.141em G\kern0.141em U\kern0.141em E}
\date{20 March 2026}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}

\theoremstyle{remark}
\newtheorem{remark}{Remark}

\theoremstyle{plain}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem*{EDMTcomplementremark}{Remark}
\newcommand{\ComplementStartMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compstart) at (0,0);%
    \node[anchor=east,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=-4mm]current page text area.west |- compstart) {\_};%
  }%
}
\newcommand{\ComplementEndMark}{%
  \tikz[remember picture,overlay,baseline]{%
    \coordinate (compend) at (0,0);%
    \node[anchor=west,inner sep=0pt,text=black,font=\normalsize\bfseries]
      at ([xshift=4mm]current page text area.east |- compend) {\_};%
  }%
}

\begin{document}

\maketitle
\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{D\'epos\'e le} 20 mars 2026. DOI de version : 10.5281/zenodo.19121231.\\
  \textit{Version canonique :} 14 septembre 2026. DOI de r\'ef\'erence : 10.5281/zenodo.22757746.\\
  1 novembre 2026. \textit{\'Etat : version canonique pr\'ecis\'ee.}\\
  22 novembre 2026. \textit{\'Etat : version canonique r\'evis\'ee.}
};
\end{tikzpicture}

\begin{tikzpicture}[remember picture,overlay]
  \node[anchor=center,inner sep=0pt] at
    ([xshift=4.5mm,yshift=-23.65mm]current page.north west) {\MarginInsertionGlyph};
\end{tikzpicture}

\begin{abstract}
For the Euclidean decomposition of the \(n\times n\) multiplication table,
the passage from \(A_n\) to \(A_{n+1}\) does not require recomputation of the
full table. The old mass is transported exactly by re-expressing the same
integers in the new base \(n+1\), and the only genuinely new contribution
comes from the newly admitted border. This yields an exact update law for
the joint distribution, and corresponding transport laws for its support and
its parity.
\end{abstract}

\section{Definition}

For \(n\ge1\), define the Euclidean joint distribution
\[
A_n(q,r)
:=
\#\{(i,j):1\le i,j\le n,\ ij=qn+r\},
\qquad
q\ge0,\quad 0\le r<n.
\]

This is the positive-indexed form of the joint quotient--remainder distribution
introduced in \textit{Euclidean Decomposition of the Multiplication Table}
~\cite{heidenthal-euclidean}.

\noindent
The natural positive address set is
\[
D_n
=
\{(q,r)\in\mathbb Z^2:
q\ge0,\ 0\le r<n,\ 1\le qn+r\le n^2\}.
\]
The transport map below acts on \(D_n\), including its zero-count cells.
The arrays \(A_n\), \(S_n\), and \(P_n\) are extended by zero outside
\(D_n\).

\noindent
Since
\[
1\le ij\le n^2,
\]
every occupied cell satisfies
\[
0\le q\le n.
\]
The terminal quotient \(q=n\) occurs only for
\[
ij=n^2,
\qquad
(q,r)=(n,0).
\]

\noindent
If \((q,r)\) is a cell of \(A_n\), then it represents the integer
\[
k=qn+r.
\]
Passing from level \(n\) to level \(n+1\) means re-expressing this same
integer in base \(n+1\):
\[
k=Q(n+1)+R,
\qquad
0\le R<n+1.
\]

\section{Euclidean transport}

\begin{lemma}
The Euclidean transport map \(\Phi_n\), sending an old cell \((q,r)\) to its
new coordinates \((Q,R)\), is
\[
\Phi_n(q,r)
=
\begin{cases}
(q,\ r-q), & r\ge q,\\[1mm]
(q-1,\ n+1+r-q), & r<q.
\end{cases}
\]
\end{lemma}

\begin{proof}
Since
\[
qn+r=q(n+1)+(r-q),
\]
the new Euclidean coordinates are obtained by reducing \(r-q\) to the
remainder interval
\[
[0,n+1).
\]

Suppose first that \(r\ge q\). Then
\[
0\le r-q<n,
\]
because \(r<n\). Hence
\[
Q=q,
\qquad
R=r-q.
\]

Now suppose that \(r<q\). Since \((q,r)\in D_n\), one has
\(qn+r\le n^2\) and hence \(q\le n\), so
\[
1
\le
n+1+r-q
\le
n.
\]
Therefore one correction by \(n+1\) gives
\[
qn+r
=
(q-1)(n+1)+(n+1+r-q),
\]
with a valid new remainder. Hence
\[
Q=q-1,
\qquad
R=n+1+r-q.
\]
\end{proof}

\noindent
\ChangeStart Two distinguished loci have simple images under the same transport rule. For
\(1\le q\le n\),
\[
\Phi_n(q,0)=(q-1,n+1-q),
\qquad
Q+R=n,
\]
while for \(1\le q<n\),
\[
\Phi_n(q,q)=(q,0).
\]
Thus remainder-zero addresses are sent to the target line \(Q+R=n\), whereas
diagonal addresses are sent to the new remainder-zero seam.\ChangeEnd

\noindent
The map \(\Phi_n\) is injective on the natural cells of \(A_n\): distinct old
cells represent distinct integers, and a fixed integer has unique Euclidean
coordinates in the new base.

\noindent
Define the transported old mass by
\[
(\Phi_nA_n)(Q,R)
:=
\sum_{\Phi_n(q,r)=(Q,R)}A_n(q,r).
\]
Equivalently,
\[
(\Phi_nA_n)(Q,R)
=
\begin{cases}
A_n(Q,Q+R), & Q+R<n,\\[1mm]
A_n(Q+1,Q+R-n), & Q+R\ge n.
\end{cases}
\]

Indeed, write
\[
k=Q(n+1)+R=Qn+(Q+R).
\]
For a transported old address, \(k\le n^2\) implies
\[
Q\le n-1,
\]
and hence
\[
Q+R\le2n-1.
\]
Its old Euclidean coordinates are therefore obtained by subtracting \(n\)
from \(Q+R\) exactly when \(Q+R\ge n\).

For arbitrary target indices with
\[
Q+R\ge2n,
\]
one has \(Q\ge n\), since \(R\le n\), and therefore
\[
k=Q(n+1)+R>n^2.
\]
No old mass reaches such a target. The second branch also returns zero,
because its old remainder
\[
Q+R-n
\]
is at least \(n\), and hence lies outside \(D_n\).
Together with the zero extension outside the old product range, this makes
the formula valid for all
\[
Q\ge0,
\qquad
0\le R<n+1.
\]

\section{Border injection}

The only new ordered pairs in the \((n+1)\times(n+1)\) multiplication table
are those involving the new index \(n+1\), namely
\[
(n+1,m),
\qquad
(m,n+1),
\qquad
1\le m\le n,
\]
together with the corner pair
\[
(n+1,n+1).
\]

\begin{lemma}
Their contribution to \(A_{n+1}\) is
\[
E_{n+1}(Q,R)
=
2\,\mathbf 1_{\{R=0,\ 1\le Q\le n\}}
+
\mathbf 1_{\{(Q,R)=(n+1,0)\}}.
\]
\end{lemma}

\begin{proof}
For \(1\le m\le n\),
\[
(n+1)m=m(n+1)+0,
\]
so each such product lands in the cell
\[
(m,0).
\]
Since both ordered pairs
\[
(n+1,m)
\qquad\text{and}\qquad
(m,n+1)
\]
occur, they contribute multiplicity \(2\) at that cell.

Finally,
\[
(n+1)^2=(n+1)(n+1)+0,
\]
so the corner pair contributes multiplicity \(1\) at
\[
(n+1,0).
\]
\end{proof}

\section{The transport update}

\begin{theorem}
For every \(n\ge1\), \(Q\ge0\), and \(0\le R<n+1\),
\[
A_{n+1}(Q,R)
=
(\Phi_nA_n)(Q,R)+E_{n+1}(Q,R).
\]
Equivalently,
\[
A_{n+1}(Q,R)
=
\begin{cases}
A_n(Q,Q+R), & Q+R<n,\\[1mm]
A_n(Q+1,Q+R-n), & Q+R\ge n
\end{cases}
+
2\,\mathbf 1_{\{R=0,\ 1\le Q\le n\}}
+
\mathbf 1_{\{(Q,R)=(n+1,0)\}}.
\]
\end{theorem}

\begin{proof}
Every ordered pair in the \((n+1)\times(n+1)\) multiplication table belongs
to exactly one of two disjoint classes:

\begin{itemize}
\item an old pair \((i,j)\) with \(1\le i,j\le n\);
\item a new pair for which \(i=n+1\) or \(j=n+1\).
\end{itemize}

\noindent
The new ordered pairs are disjoint from the old ordered pairs, but their
product values can coincide; at a shared target cell, the two multiplicities
are added.

\noindent
An old pair represents the same integer as before and is transported by
Euclidean re-expression in base \(n+1\). Its contribution is therefore
contained in
\[
(\Phi_nA_n)(Q,R).
\]
The new pairs contribute exactly the border term
\[
E_{n+1}(Q,R).
\]
The two classes are disjoint and exhaust the enlarged multiplication table,
which proves the identity.
\end{proof}

\begin{corollary}[Mass balance]
The update preserves the total-mass identity
\[
\sum_{Q\ge0}\sum_{R=0}^{n}A_{n+1}(Q,R)
=
(n+1)^2.
\]
More precisely,
\[
\sum_{Q,R}(\Phi_nA_n)(Q,R)=n^2
\]
and
\[
\sum_{Q,R}E_{n+1}(Q,R)=2n+1.
\]
Thus
\[
(n+1)^2=n^2+(2n+1).
\]
\end{corollary}

\begin{proof}
Transport merely re-expresses the \(n^2\) old ordered pairs and therefore
preserves their total mass. The border contains \(2n\) off-corner ordered
pairs and one corner pair, giving total mass \(2n+1\).
\end{proof}

\section{Support and parity}

Define the support and parity by
\[
S_n(q,r)
:=
\mathbf 1_{\{A_n(q,r)>0\}},
\qquad
P_n(q,r)
:=
A_n(q,r)\pmod2.
\]
Because \(\Phi_n\) is injective on the natural old cells, transported support
and parity may be written as
\[
(\Phi_nS_n)(Q,R)
=
\begin{cases}
S_n(Q,Q+R), & Q+R<n,\\[1mm]
S_n(Q+1,Q+R-n), & Q+R\ge n,
\end{cases}
\]
and
\[
(\Phi_nP_n)(Q,R)
=
\begin{cases}
P_n(Q,Q+R), & Q+R<n,\\[1mm]
P_n(Q+1,Q+R-n), & Q+R\ge n.
\end{cases}
\]

\noindent
Also define the border-support term
\[
B_{n+1}(Q,R)
:=
\mathbf 1_{\{R=0,\ 1\le Q\le n+1\}}.
\]

\begin{theorem}
The support update law is
\[
S_{n+1}(Q,R)
=
(\Phi_nS_n)(Q,R)\vee B_{n+1}(Q,R),
\]
where \(\vee\) denotes logical OR.
Equivalently,
\[
S_{n+1}(Q,R)
=
\left[
\begin{cases}
S_n(Q,Q+R), & Q+R<n,\\[1mm]
S_n(Q+1,Q+R-n), & Q+R\ge n
\end{cases}
\right]
\vee
\mathbf 1_{\{R=0,\ 1\le Q\le n+1\}}.
\]
\end{theorem}

\begin{proof}
A cell of \(S_{n+1}\) is occupied if and only if it receives at least one old
product through Euclidean transport or at least one new border product
involving \(n+1\).
\end{proof}

\begin{theorem}
The parity update law is
\[
P_{n+1}(Q,R)
=
(\Phi_nP_n)(Q,R)
\oplus
\mathbf 1_{\{(Q,R)=(n+1,0)\}},
\]
where \(\oplus\) denotes addition modulo \(2\).
Equivalently,
\[
P_{n+1}(Q,R)
=
\left[
\begin{cases}
P_n(Q,Q+R), & Q+R<n,\\[1mm]
P_n(Q+1,Q+R-n), & Q+R\ge n
\end{cases}
\right]
\oplus
\mathbf 1_{\{(Q,R)=(n+1,0)\}}.
\]
\end{theorem}

\begin{proof}
Reduce the transport update modulo \(2\). The doubled border term
\[
2\,\mathbf 1_{\{R=0,\ 1\le Q\le n\}}
\]
vanishes modulo \(2\), so only the corner term survives.
\end{proof}

\clearpage
\begin{remark}[Arithmetic and logical shadows]
The multiplicity, support, and parity updates are three coefficient-level
readings of the same transport decomposition.
Define
\[
\beta:\mathbb{Z}_{\ge0}\longrightarrow\{0,1\}
\qquad
\beta(m):=\mathbf 1_{\{m>0\}},
\]
and
\[
\pi:\mathbb{Z}_{\ge0}\longrightarrow\mathbb{F}_2
\qquad
\pi(m):=m\bmod2.
\]

For nonnegative integers \(a\) and \(b\),
\[
\beta(a+b)=\beta(a)\vee\beta(b),
\]
while
\[
\pi(a+b)=\pi(a)\oplus\pi(b).
\]
Thus the multiplicity law
\[
A_{n+1}
=
\Phi_nA_n+E_{n+1}
\]
projects under \(\beta\) to the support law
\[
S_{n+1}
=
\Phi_nS_n\vee B_{n+1},
\]
and under \(\pi\) to the parity law
\[
P_{n+1}
=
\Phi_nP_n
\oplus
\mathbf 1_{\{(Q,R)=(n+1,0)\}}.
\]
The border term has two distinct shadows:
\[
\beta(E_{n+1})=B_{n+1},
\]
whereas
\[
\pi(E_{n+1})
=
\mathbf 1_{\{(Q,R)=(n+1,0)\}},
\]
because its doubled off-corner contribution vanishes modulo \(2\).

\begin{center}
\textit{Multiplicity is arithmetic, support is existence, and parity is
modulo-two memory.}
\end{center}
\end{remark}

\begin{remark}
Thus the Euclidean decomposition evolves recursively under
\[
n\longmapsto n+1:
\]
multiplicity is transported with border injection, support is transported
with border union, and parity is transported with only a single surviving
corner bit.
\end{remark}

\clearpage
\setcounter{page}{1}
\setcounter{theorem}{3}
\setcounter{lemma}{2}
\setcounter{corollary}{1}
\let\remark\EDMTcomplementremark
\let\endremark\endEDMTcomplementremark

\begin{tikzpicture}[remember picture,overlay]
\node[
  anchor=north west,
  align=left,
  font=\footnotesize\sffamily,
  text=black!80
] at ([xshift=10mm,yshift=-8mm]current page.north west) {
  \textit{Source :} 14 septembre 2026. DOI de r\'ef\'erence : \href{https://doi.org/10.5281/zenodo.22757746}{10.5281/zenodo.22757746}.\\
  1 novembre 2026. \textit{Compl\'ement au canon.}
};
\end{tikzpicture}

\begin{proposition}[Image and borrow region]
\ComplementStartMark{}For every \(n\ge1\),
\[
\Phi_n(D_n)
=
\{(Q,R)\in D_{n+1}:Q(n+1)+R\le n^2\}.
\]
Consequently the address complement \(D_{n+1}\setminus\Phi_n(D_n)\) has exactly
\(2n+1\) cells. Moreover, exactly
\[
\frac{n(n-1)}2+1
\]
of the \(n^2\) source addresses use the borrow branch \(r<q\).
\end{proposition}

\begin{proof}
The old address set represents exactly the integers \(1,\ldots,n^2\). Re-expressing
those same integers in base \(n+1\) gives precisely the displayed image, and
injectivity gives a bijection onto it. Since
\[
|D_{n+1}|-|D_n|=(n+1)^2-n^2=2n+1,
\]
the complement has the stated cardinality.

For the branch count, the row \(q=0\) contributes none. For each
\(q=1,\ldots,n-1\), all \(n\) remainders occur and exactly \(q\) satisfy
\(r<q\). The terminal source address \((n,0)\) contributes one further borrow.
Thus
\[
\sum_{q=1}^{n-1}q+1=\frac{n(n-1)}2+1.
\]
\end{proof}

\begin{theorem}[Exact new remainder-zero seam]
For every \(n\ge1\) and \(Q\ge0\),
\[
A_{n+1}(Q,0)=
\begin{cases}
0, & Q=0,\\
A_n(Q,Q)+2, & 1\le Q<n,\\
2, & Q=n,\\
1, & Q=n+1,\\
0, & Q>n+1.
\end{cases}
\]
In particular, every positive cell of the new remainder-zero seam is supported:
\[
S_{n+1}(Q,0)=1
\qquad(1\le Q\le n+1).
\]
\end{theorem}

\begin{proof}
Set \(R=0\) in the exact update. For \(1\le Q<n\), inverse transport recovers
the old diagonal address \((Q,Q)\), and the border contributes two witnesses.
At \(Q=n\), the inverse request lies outside \(D_n\), while the border contributes
two; at \(Q=n+1\), only the corner contributes one. The cases \(Q=0\) and
\(Q>n+1\) represent, respectively, the excluded zero product and products above
the new maximum.
\end{proof}

\noindent
For a positive integer \(N\), put
\[
G(N)=\sum_{i=1}^{N}\gcd(i,N).
\]

\begin{theorem}[Diagonal gcd identity]
Let \(N=n+1\). Then
\[
\sum_{q=1}^{n-1}A_n(q,q)
=
\sum_{i=1}^{n}\bigl(\gcd(i,N)-1\bigr)
=
G(N)-(2N-1)
=
\sum_{d\mid N}d\,\varphi(N/d)-(2N-1).
\]
\end{theorem}

\begin{proof}
The old diagonal cell \((q,q)\) represents \(qN\). Hence the left side counts
all ordered witnesses \((i,j)\in\{1,\ldots,N-1\}^2\) satisfying \(N\mid ij\).
For fixed \(i\), the congruence \(ij\equiv0\pmod N\) has exactly
\(\gcd(i,N)\) residue solutions modulo \(N\), exactly one of which is the zero
class. Summing the remaining solutions gives the first equality.

Adding the missing term \(\gcd(N,N)=N\) and subtracting the \(N-1\) unit
contributions yields \(G(N)-(2N-1)\). Grouping the gcd sum according to
\(d=\gcd(i,N)\) gives
\[
G(N)=\sum_{d\mid N}d\,\varphi(N/d).
\]
\end{proof}

\begin{corollary}[Prime incoming base]
For \(n\ge1\),
\[
n+1\text{ is prime}
\quad\Longleftrightarrow\quad
A_n(q,q)=0\ \text{for every }1\le q<n.
\]
\end{corollary}

\begin{proof}
The diagonal multiplicities are nonnegative, so they all vanish exactly when
their sum vanishes. By the gcd identity this is equivalent to
\(\gcd(i,n+1)=1\) for every \(1\le i<n+1\), which is equivalent to primality.
\end{proof}

\begin{remark}[The first diagonal cell]
For \(n\ge2\), primality itself is already detected by the first diagonal
cell:
\[
n+1\text{ is prime}
\quad\Longleftrightarrow\quad
A_n(1,1)=0.
\]
Indeed, the cell \((1,1)\) represents \(n+1\), and it is occupied exactly
when \(n+1\) has a nontrivial factorization with both factors at most \(n\).

The diagonal gcd identity is stronger: it describes the entire old diagonal
and identifies its total multiplicity with the nontrivial gcd structure of
the incoming base.
\end{remark}

\noindent
Let
\[
\mathcal P_n=\{ij:1\le i,j\le n\},
\qquad
D(n)=|\mathcal P_n|,
\qquad
W(n)=\sum_{k\in\mathcal P_n}k.
\]

\begin{theorem}[Exact distinct-support growth]
For every \(n\ge1\),
\[
D(n+1)-D(n)
=
n+1-\sum_{q=1}^{n-1}S_n(q,q),
\]
and
\[
W(n+1)-W(n)
=
(n+1)\left[
\frac{(n+1)(n+2)}2
-
\sum_{q=1}^{n-1}q\,S_n(q,q)
\right].
\]
\end{theorem}

\begin{proof}
The only candidate new product values are the \(n+1\) border multiples
\((n+1)m\), \(1\le m\le n+1\). For \(1\le m\le n-1\), the value
\((n+1)m=mn+m\) already occurs precisely when the old diagonal support cell
\((m,m)\) is occupied. The final two candidate values exceed \(n^2\) and are
necessarily new. Removing exactly the previously supported diagonal candidates
gives the first identity. Summing the same candidate values, rather than merely
counting them, gives the second.
\end{proof}

\noindent
For \(k\ge1\), write
\[
M_n(k)=\#\{(i,j):1\le i,j\le n,\ ij=k\}.
\]
Define the unordered collision count and ordered collision energy by
\[
\mathcal C_n^\times=\sum_{k\ge1}\binom{M_n(k)}2,
\qquad
\mathcal E_n^\times=\sum_{k\ge1}M_n(k)^2.
\]

\begin{theorem}[Exact collision and energy growth]
For every incoming base \(N\ge2\),
\[
\mathcal C_N^\times-\mathcal C_{N-1}^\times=2G(N)-3N+1,
\]
and
\[
\mathcal E_N^\times-\mathcal E_{N-1}^\times=4G(N)-4N+1.
\]
\end{theorem}

\begin{proof}
For each \(m=1,\ldots,N-1\), the new border contributes two ordered witnesses
to the product \(Nm\). Let \(a_m=M_{N-1}(Nm)\). The number of newly created
unordered collisions at that product is
\[
\binom{a_m+2}{2}-\binom{a_m}{2}=2a_m+1.
\]
The corner \(N^2\) is a new product with one witness and creates no collision.
Therefore
\[
\mathcal C_N^\times-\mathcal C_{N-1}^\times
=2\sum_{m=1}^{N-1}a_m+(N-1).
\]
The sum of the \(a_m\) is the old multiplicity on products divisible by \(N\),
which by the diagonal gcd identity equals \(G(N)-(2N-1)\). Substitution yields
the first formula.

Since
\[
M_n(k)^2=2\binom{M_n(k)}2+M_n(k),
\]
summing over \(k\) gives \(\mathcal E_n^\times=2\mathcal C_n^\times+n^2\). Taking consecutive differences and
using the collision formula gives the energy increment.
\end{proof}

\begin{theorem}[Squarefree classification on the zero seam]
Write \(N=st^2\), where \(s\) is squarefree. Then for \(1\le Q\le N\),
\[
P_N(Q,0)=1
\quad\Longleftrightarrow\quad
Q=su^2\ \text{for some }1\le u\le t.
\]
Hence exactly \(t\) positive remainder-zero cells have odd multiplicity.
\end{theorem}

\begin{proof}
The cell \((Q,0)\) represents the product \(NQ\). Under transposition
\((i,j)\mapsto(j,i)\), every off-diagonal factorization of \(NQ\) is paired
with a distinct transpose, while a diagonal factorization \((a,a)\) exists
exactly when \(NQ=a^2\). Since \(Q\le N\), one has \(NQ\le N^2\), so in
the square case \(a\le N\) and the diagonal witness lies in the table.
Therefore the multiplicity is odd exactly when \(NQ\) is a square. Because
\(N=st^2\), this is equivalent to \(sQ\) being a square. Since \(s\) is squarefree, prime-exponent parity forces
\(Q=su^2\). The condition \(Q\le N=st^2\) is then exactly \(u\le t\).
\end{proof}

\begin{theorem}[Arbitrary product-weight update]
For any function \(f:\mathbb Z_{>0}\to\mathbb C\), define
\[
F_n(f)=\sum_{k\ge1}f(k)M_n(k)
      =\sum_{i,j=1}^{n}f(ij).
\]
Then
\[
F_{n+1}(f)-F_n(f)
=
2\sum_{j=1}^{n}f((n+1)j)+f((n+1)^2).
\]
\end{theorem}

\begin{proof}
Subtract the old \(n\times n\) witness square from the enlarged
\((n+1)\times(n+1)\) square. Each off-corner boundary position occurs in a
transposed pair and contributes \(f((n+1)j)\) twice; the corner contributes
\(f((n+1)^2)\) once. No regularity assumption on \(f\) is needed because every
sum is finite.
\end{proof}

\clearpage
\begin{corollary}[Exact product moments]
For every nonnegative integer \(m\),
\[
\sum_{(q,r)\in D_n}(qn+r)^mA_n(q,r)
=
\left(\sum_{j=1}^{n}j^m\right)^2.
\]
\end{corollary}

\begin{proof}
The left side is the weighted sum over all ordered witnesses, hence
\[
\sum_{i,j=1}^{n}(ij)^m
=
\left(\sum_{i=1}^{n}i^m\right)
\left(\sum_{j=1}^{n}j^m\right).
\]
The factors are identical.\ComplementEndMark
\end{proof}


\clearpage
\section*{Bibliographical note}
\noindent\textit{18 December 2026.}

The preceding canonical revision and the \emph{Compl\'ement au canon}
retain their respective texts and statement numbering. This note records
connections between their update laws, the preceding works and classical
arithmetic data.

\subsection*{The positive-indexed array and the diagonal}

In the convention of the present note, the flattened multiplicities
\(M_n(k)=A_n(\lfloor k/n\rfloor,k\bmod n)\), \(1\le k\le n^2\),
are the \(n\)-th row of A395373~\cite{a395373}. They coincide, for positive
products, with row \(n+1\) of A399086~\cite{a399086}, whose zero-based
convention corresponds to the array of \emph{Euclidean Decomposition
of the Multiplication Table}~\cite{opening}. The product counts are
unchanged by this re-indexing, but their quotient--remainder addresses
are not.

Let \(T(N,Q)\) denote the zero-based remainder-zero slice
A393746~\cite{a393746}. For \(N=n+1\), the transport of the diagonal gives
\[
 A_n(q,q)=T(N,q)\qquad(1\le q<n).
\]
The incoming positive seam therefore satisfies
\[
 A_N(Q,0)=
 \begin{cases}
 T(N,Q)+2,&1\le Q<N,\\
 1,&Q=N.
 \end{cases}
\]
The corresponding seam sum, in either the positive or zero-based convention,
is the zero-remainder entry of A095026~\cite{a095026},
\[
 \sum_{Q=1}^{N} A_N(Q,0)=G(N)=\operatorname{A018804}(N).
\]
This equality is also a direct consequence of the congruence count in the
diagonal gcd identity: the two factor windows are complete residue systems
modulo \(N\). The function \(G\) is Pillai's gcd-sum function
(A018804~\cite{a018804}); see T\'oth~\cite{toth2010} for its
classical properties.

\subsection*{Distinct-product growth}

The functions \(D(n)\) and \(W(n)\) in the complement are
A027424~\cite{a027424} and A321165~\cite{a321165}, respectively.
Write \(d_+(k)=\min\{d\mid k:d\ge\sqrt{k}\}\), the upper central
divisor (A033677~\cite{a033677}). This is the smallest positive table
order admitting \(k\). The divisor criterion in
\emph{Divisor--Window Formula for the Euclidean Decomposition of the
Multiplication Table}~\cite{window} and the support interpretation in
\emph{The Support of the Euclidean Decomposition of the Multiplication
Table}~\cite{support} thus give, for \(N\ge2\),
\[
 \mathcal P_N\setminus\mathcal P_{N-1}=\{k\ge1:d_+(k)=N\}.
\]
The exact distinct-support growth laws express the cardinality and
sum of this first-appearance set through the previous diagonal.

\clearpage
\subsection*{Collision energy and the gcd-sum function}

The ordered energy \(\mathcal E_n^\times\) counts the solutions of
\(ij=uv\) with \(1\le i,j,u,v\le n\). It is consequently the
positive singular-matrix count A134506~\cite{a134506}. Including zero
factors in \(\{0,\ldots,n\}\) adds only the square of the zero-product
multiplicity, so that
\[
 \operatorname{A059306}(n)
 =\mathcal E_n^\times+(2n+1)^2
\]
(A059306~\cite{a059306}). Summing the energy increment of the
complement (with \(\mathcal E_1^\times=1\)) gives
\[
 \mathcal E_n^\times
 =4\sum_{N=1}^{n}G(N)-2n^2-n
 =4\operatorname{A272718}(n)-2n^2-n,
\]
where A272718~\cite{a272718} is the summatory gcd-sum function.
Likewise \(\mathcal C_n^\times=(\mathcal E_n^\times-n^2)/2\).

This is the same equal-product counting problem studied by
Shi~\cite{shi2008} and Liu and Zhai~\cite{liuzhai2012}. In particular,
the latter connect its asymptotic evaluation with the summatory gcd-sum
function. The established leading asymptotic in this notation is
\[
 \mathcal E_n^\times\sim\frac{12}{\pi^2}n^2\log n.
\]
The transport identity gives the exact consecutive increment of this
classical counting function via the incoming base.

\subsection*{Parity and product weights}

Writing \(N=st^2\) with \(s\) squarefree, the squarefree part \(s\) and
the square-root factor \(t\) are A007913~\cite{a007913} and
A000188~\cite{a000188}, respectively. The latter is therefore also the
number of odd cells on the positive remainder-zero seam of \(A_N\).

For the first product moment, the complement's moment formula reduces to
\[
 F_n(k\mapsto k)=\left(\frac{n(n+1)}2\right)^2
 =\operatorname{A000537}(n),
\]
with increment \(N^3\) at the incoming base \(N\), the usual sum-of-cubes
identity (A000537~\cite{a000537}).

\end{document}